\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=0.92in]{geometry}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}\newcommand{\End}{\operatorname{End}}\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Res}{\operatorname{Res}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{lemma}[theorem]{Lemma}\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\title[Gauss--Manin sectors of a Mumford family]{Split Gauss--Manin sectors and arithmetic descent in the conductor-seven Mumford family}
\author{J. Vincent Santini}
\date{24 December 2026}
\newcommand{\D}{\mathfrak d}
\newcommand{\R}{\mathbb R}
\newcommand{\ad}{\operatorname{Ad}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\slt}{\mathfrak{sl}_2}
\newcommand{\sll}{\mathfrak{sl}_3}
\newcommand{\Ql}{\overline{\Q}}
\newcommand{\B}{\mathcal B}
\newcommand{\h}{\mathrm{Hdg}}
\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\Cor}{\operatorname{Cor}}
\hypersetup{pdftitle={Split Gauss-Manin sectors and arithmetic descent in the conductor-seven Mumford family},pdfauthor={J. Vincent Santini}}
\makeatletter
\def\Small{\@setfontsize\Small{10}{12}}
\def\SMALL{\@setfontsize\SMALL{10}{12}}
\def\Tiny{\@setfontsize\Tiny{10}{12}}
\def\tiny{\@setfontsize\tiny{10}{12}}
\makeatother
\begin{document}
\begin{abstract}
We give a Gauss--Manin proof of the Mumford property of the conductor-seven family of Bouchet, Hanselman, Pieper and Schiavone. A single horizontal endomorphism of the exterior square bounds the dimension of connected monodromy by nine. Local monodromy then determines the three simple factors, their field of definition and the tensor representation. The primitive horizontal algebra splits over $\Q(t)$, whereas its rational Betti counterpart is the cubic field $K=\Q(\zeta_7)^+$. At every smooth rational parameter the absolute Hodge action on this family algebra is restriction to $K$. Thus if a cycle over a number field has nonscalar projection to the family algebra, its field of definition must contain $K$. The argument gives no algebraicity assertion for exceptional Hodge classes.
\end{abstract}
\maketitle
\noindent\emph{Created with the help of my AI assistant. AI systems contributed substantially to the arguments, code, computations and exposition; see ``Disclosure.''}

\section{The family and its two rational structures}
Bouchet, Hanselman, Pieper and Schiavone (BHPS) proved that two explicit genus-four families have Jacobians of Mumford type \cite[Theorems 1.2 and 4.15]{BHPS}.
For the first family we recover the generic Mumford--Tate group from the differential equation. The same computation distinguishes two rational structures on the complex algebra of flat operators on primitive second cohomology. Their difference determines an arithmetic action.

Consider the smooth projective hyperelliptic family over $U=\mathbb P^1_{\Q}\setminus\{0,1,\infty\}$ given by \cite[Theorem 1.2(i), (1.1)]{BHPS}.
\begin{align*}
 y^2=f_t(x)=t\bigg(&\left(t-\frac{27}{16}\right)x^{10}-\frac{567}{64}x^9-\frac{189}{4}tx^8\\
 &+\left(-84t^2-\frac{189}{4}t\right)x^7-189t^2x^6-\frac{189}{2}t^2x^5\\
 &+84t^3x^4+108t^3x^3-28t^4x\bigg).
\end{align*}
Let $\pi\colon X\to U$ be its relative Jacobian, $V$ a fibre of $R^1\pi_*\Q$ on $U(\C)$ and $H$ the first de Rham cohomology over $\Q(t)$ with its Gauss--Manin connection. We identify the first cohomologies of the curve and its Jacobian by Abel--Jacobi. The principal polarization $\theta$ gives a horizontal decomposition
\[
 W=\bigwedge^2 H=L\oplus W_0,\qquad L=\Q(t)\theta,\qquad
 W_0=\ker(v\mapsto v\smile\theta^3).
\]
We use the same subscripts on Betti cohomology. Put $K=\Q(\zeta_7+\zeta_7^{-1})$, a cyclic cubic field. A point is Hodge-generic if its Mumford--Tate group is the generic one after transport.

\begin{theorem}\label{main}
The connected algebraic monodromy $D$ on $V$ is the derived group of the generic Mumford--Tate group. It is the image of $\Res_{K/\Q}\SL_1(\B)$ for a quaternion algebra $\B/K$ split at exactly one real place, with $\Cor_{K/\Q}\B\simeq M_8(\Q)$. Over $\C$ the representation of the simply connected cover is the tensor product of the three standards.

The algebra of horizontal endomorphisms of $W$ over $\Q(t)$ is $\Q^4$, with self-adjoint orthogonal idempotents of ranks $1,9,9,9$. Extension of constants to $\C$ gives $\C^4$. The rational Betti commutant on the primitive summand is $K$. Its flat operators are Hodge endomorphisms on every smooth fibre and exhaust them at Hodge-generic points.
\end{theorem}

Let $A=X_{t_0}$ for $t_0\in U(\Q)$ and $E=H^2_{\mathrm{prim}}(A(\C),\Q)$. Denote the flat copy of $K$ in $\End_{\h}(E)$ by $K_{t_0}$. For a codimension-two cycle $Z$ on $A^2$ with rational coefficients define its \emph{primitive action} on $E$ by
\begin{equation}\label{z}
 z_Z(v)=\pi_0\,p_{2*}\bigl(p_1^*(v\theta^2)\smile[Z]\bigr),\qquad
 \pi_0(w)=w-\frac{\int_Aw\theta^3}{\int_A\theta^4}\theta .
\end{equation}
Here $p_i$ are the two projections. Only the $(2,2)$ K\"unneth component contributes. Write $\pr_K$ for orthogonal projection to $K_{t_0}$ under $(x,y)\mapsto\Tr_E(xy)$.

\begin{theorem}\label{gal}
Under the action on absolute Hodge classes, $\Gal(\Ql/\Q)$ stabilizes $K_{t_0}$ and acts by restriction to $K$. If $Z$ is defined over a number field $k\subset\Ql$ and $\pr_K(z_Z)$ is nonscalar, then $K\subseteq k$. At Hodge-generic points $\pr_K(z_Z)=z_Z$. At special points the conclusion concerns only the indicated projection.
\end{theorem}

\subsection*{Relation to earlier work}
Mumford's construction \cite{Mumford} provides the model for Theorem~\ref{main}. BHPS establish the Shimura property in Proposition~4.14. The proof of their Theorem~4.15 identifies the quaternion algebra using Takeuchi \cite[Proposition 5]{Takeuchi}, then uses Moonen's classification \cite{Moonen} to obtain Mumford type. We use their curve equation and derive the representation independently. We do not recover their uniformization or level structure.
Hazama \cite[\S5]{Hazama} showed that divisor products do not exhaust the Hodge classes on the square. Galluzzi \cite[Propositions 4.1--4.2]{Galluzzi} describes the corresponding primitive invariants. For any abelian fourfold of Mumford type, Galluzzi \cite[Theorem~3.4, Proposition~4.7]{GalluzziKS} had already decomposed the exterior square as in~\eqref{sectors} and shown that the nine-dimensional summand of the symmetric square has the associated cubic field as its Hodge endomorphism algebra. See also \cite[(5.9)]{Notes} and \cite[\S5.1]{BHPS}. For the low-dimensional classification see \cite{MZ}. Noot \cite{Noot} studies $\ell$-adic representations of Mumford type. Gallese, Goodson and Lombardo \cite{GGL} study fields of definition of exceptional classes for other Jacobians. Here the rational splitting over $\Q(t)$ permits a uniform calculation even when the fibre has additional Hodge endomorphisms.
Zheng \cite{Zheng} has announced algebraic cycles representing the exceptional classes on the square, under a hypothesis on the quaternion algebra. We have not verified that announcement and use nothing from it. If such cycles exist for the present family, Theorem~\ref{gal} applies to them: a cycle whose projection to $K_{t_0}$ is nonscalar cannot be defined over a number field that does not contain $K$.
\section{The connection and its local monodromy}\label{local}

\subsection{Reduction in odd degree}
Set $z=1/x$, $Y=y/x^5$ and $g=z^{10}f_t(1/z)$, so that $Y^2=g$.
The leading coefficient of $g$ is $-28t^5$ and the discriminant in $z$ is
\[
 56706053154719388777835462656\,t^{44}(t-1)^{12}.
\]
Thus the degree-nine model is smooth over $U$, including at $t=27/16$.
Removing its unique point at infinity leaves first de Rham cohomology
unchanged by the residue sequence. On this affine curve the odd
differentials for the hyperelliptic involution are the polynomial
multiples of $dz/(2Y)$. Indeed $dz/Y$ trivializes the differential sheaf even at the simple
branch points, where $dz/Y=2\,dY/(\partial_z g)$. The even differentials descend to the affine line and are exact.
The odd exact differentials are
\[
 d_z(hY)=(2g\partial_z h+h\partial_z g)\,\frac{dz}{2Y},
 \qquad h\in\Q(t)[z].
\]
For $h\ne0$ the numerator has degree $\deg h+8$. Reduction by leading
terms gives the basis $\eta_j=z^j\,dz/(2Y)$, $0\le j\le7$, with the
first four forms spanning the holomorphic subspace.

Write $N_j=-z^j\partial_tg/2$. Since $g$ is squarefree there is a unique
polynomial $q_j$ of degree below nine such that
$q_j\partial_zg\equiv-N_j\pmod g$. Define
\[
 b_j=\frac{N_j-2g\partial_zq_j+q_j\partial_zg}{g}.
\]
This polynomial has degree at most seven. Differentiating at fixed $z$
and subtracting $d_z(q_j/Y)$ gives $b_j\,dz/(2Y)$. This calculation
may be made away from the branch points, since restriction to that open
curve is injective on first de Rham cohomology. In the convention
$\nabla=d+B\,dt$ the entry $B_{ij}$ is the coefficient of $z^i$ in $b_j$.
In particular the Higgs map at $t=2$, evaluated on $\partial_t$, has
\[
 B_{40}(2)=-\frac{94}{27},\qquad
 \det\bigl(B_{ij}(2)\bigr)_{4\le i\le7,\ 0\le j\le3}
 =\frac{140}{19683}.
\]
The period map is therefore nonconstant.

\subsection{Logarithmic gauges}
Choose positive based loops around $0,1,\infty$ with monodromy matrices
satisfying $M_\infty M_1 M_0=I$.
\begin{lemma}\label{inertia}
The local monodromies on first cohomology satisfy
$M_0^2=-I$, $M_1^7=I$ and $M_\infty^3=I$.
The eigenvalues of $M_1$ are the seven seventh roots of unity and one
additional copy of $1$.
\end{lemma}
\begin{proof}
Use $u=t,t-1,1/t$ at the three respective punctures.
Let $e_0,\ldots,e_7$ be the coordinate vectors and
$N=\left.((t-1)^2B)\right|_{t=1}$. The reduction above gives
$\operatorname{rank}N=2$. Use the invertible meromorphic gauges
\begin{align*}
 G_0&=\operatorname{diag}(u^{-3},u^{-2},u^{-2},u^{-1},u^{-1},1,1,1),\\
 G_1&=(u^{-1}Ne_0, u^{-1}Ne_1,e_0,e_1,e_2,e_3,e_4,e_5),\\
 G_\infty&=\operatorname{diag}(1,1,1,1,u^{-1},u^{-1},u^{-1},u^{-2}).
\end{align*}
In particular the last two rows of $(Ne_0,Ne_1)$ form the matrix
$\left(\begin{smallmatrix}0&-5/54\\14/27&0\end{smallmatrix}\right)$, so $\det G_1=35/(729u^2)$. For each $G$ the matrix
\[
 A=G^{-1}\left(\frac{dt}{du}B(t(u))G+\partial_uG\right)
   =\frac{R}{u}+D_0+O(u)
\]
has a simple pole. At $0$ and $\infty$ the extreme eigenvalues of $R$
differ by one. Let $P$ be the spectral projector of $R$ for its smallest
eigenvalue $r$, given by
$P=\prod_{s\ne r}(R-sI)/(r-s)$ over distinct eigenvalues.
The further change of frame $I-P+uP$ gives a logarithmic connection
with residue
\[
 R'=R+P+PD_0(I-P).
\]
Indeed $P$ commutes with $R$, and only the block from $I-P$ to $P$
of the constant term gains a pole. At $1$ set $R'=R$.

The following table gives the spectra with multiplicities in brackets.
The entries follow by evaluating $uA$ and its derivative at $u=0$ to
obtain $R$ and $D_0$, then forming $R'$ as above. Both residues are
diagonalizable in each row, as verified by exact eigenspace dimensions
in \texttt{verify.py}.
\begin{center}
\small
\begin{tabular}{@{}ccc@{}}
\toprule
Point & Spectrum of $R$ & Spectrum of $R'$\\
\midrule
$0$ & $-17/4,\ (-15/4)^{[4]},\ (-13/4)^{[3]}$
    & $(-15/4)^{[4]},\ (-13/4)^{[4]}$\\
$1$ & $(-5,-4,-3,-2,-1,0,0,1)/7$ & unchanged\\
$\infty$ & $4/3,\ (5/3)^{[3]},\ 2^{[2]},\ (7/3)^{[2]}$
    & $(5/3)^{[3]},\ 2^{[2]},\ (7/3)^{[3]}$\\
\bottomrule
\end{tabular}
\end{center}
The eigenvalues of each $R'$ lie in an interval of length strictly less
than one. By \cite[II, Corollary~5.6]{DeligneReg}, the corresponding
monodromy is conjugate to $\exp(-2\pi iR')$. The asserted relations and
spectrum follow.
\end{proof}
\section{A horizontal operator and its stabilizer}\label{witness}
For an $8\times8$ matrix $X$ let $\delta(X)$ act by
$v\wedge w\mapsto Xv\wedge w+v\wedge Xw$. Use lexicographically ordered pairs $0\le i<j\le7$. Put
\[
 B_2=\delta(B),\quad S=t^4(t-1)^2,\quad f=t^6(t-1)^3,\quad
 M=SB_2,\quad Q=S f'/f .
\]
Here $f$ is a clearing factor, distinct from the curve polynomial $f_t$.
The matrix $M$ has polynomial entries of degree at most seven. A horizontal endomorphism $C$ satisfies $C'+[B_2,C]=0$. On writing $C=H_C/f$ this becomes
\begin{equation}\label{eq:clear}
 \mathcal R(H_C):=SH_C'+[M,H_C]-QH_C=0.
\end{equation}
We first need just one solution. Appendix~\ref{app} explains the degree bound and a separate exhaustive computation.

\begin{lemma}\label{certificate}
There is a polynomial solution $H_C$ of degree eleven. Its value $A_0=H_C(2)$ is semisimple with eigenvalues and multiplicities
\begin{center}
\small
\begin{tabular}{@{}cc@{\qquad\qquad}cc@{}}\toprule
Eigenvalue & Mult. & Eigenvalue & Mult.\\\midrule
$-444399398767899/24678144160880$ & 1 &$112947/92120$&9\\
$23295/18424$&9 &$231234231/169592920$&9\\\bottomrule
\end{tabular}
\end{center}
The map $\Psi\colon\gl_8\to M_{28}$, $X\mapsto[\delta(X),A_0]$, has rank at least $54$.
For the Taylor recursion \eqref{rec} below, the $6272\times784$ system imposing $A_{14}=\cdots=A_{21}=0$ has rank $780$ modulo $1009$.
\end{lemma}
\begin{proof}
Here are the data for a rational linear calculation, including the normalization needed to reproduce $A_0$. Expand at $u=t-2$ and use row-major vectorization starting at zero. For a variable initial matrix $A_0$ let
\begin{equation}\label{rec}
 F_k=\sum_{j=0}^k A_j u^j,\qquad
 A_{k+1}=-\frac{[u^k]\mathcal R(F_k)}{(k+1)S(2)} .
\end{equation}
Indeed the only missing term in degree $k$ is $(k+1)S(2)A_{k+1}$, with $S(2)=16$.
Impose $A_{14}=\cdots=A_{21}=0$. For explicit replication, the following algorithm specifies the matrix without a separate table of 784 fractions.
\begin{enumerate}
\item Apply \eqref{rec} through $k=20$ to each matrix unit as initial value. Stack its vectorized coefficients of orders $14$ to $21$ into a column. The resulting $6272\times784$ matrix has rank $780$ modulo $1009$ with nonpivot columns $531,615,782,783$.
\item Solve this homogeneous system over $\Q$ with the four nonpivot coordinates fixed, in that order, at $(0,0,1,0)$. Equivalently, solve modulo the primes in Appendix~\ref{app}, combine coordinatewise by Chinese remaindering and use rational reconstruction. The modular pivot minor implies uniqueness for this normalization.
\item With the reconstructed $A_0$, form $F_{13}$ by \eqref{rec} over $\Q$. For $0\le k\le20$ every entry of $[u^k]\mathcal R(F_{13})$ is zero. These $21\cdot784=16464$ exact tests exhaust the residual by the degree bound. They prove existence independently of the reconstruction method. The final two coefficients $A_{12}$ and $A_{13}$ vanish, while $(A_{11})_{21,3}=-27849/2422756$. This establishes the degree of this solution. The nullities of $A_0-\lambda I$ give the table. These are eigenvalues of $A_0$, so those of $C(2)$ are divided by $f(2)=64$.
\item Form the matrix of $\Psi$ with columns indexed by $E_{ij}$ in order $8i+j$. Its entries are integral at $1009$. In rows $0$ through $53$ and columns
\[
 0,\ldots,29,\quad32,\ldots,46,\quad48,\ldots,53,\quad56,57,58
\]
the determinant is $815$ modulo $1009$. This proves the stated lower bound over $\Q$ and $\C$.
\end{enumerate}
The short verification in \texttt{verify.py} starts with the rational matrix in \texttt{seed.txt} and carries out the last two steps. The first two can be repeated from the curve by \texttt{regenerate.py}.
\end{proof}

\begin{proposition}\label{bound}
The Lie algebra $\D=\Lie D$ is nonzero and semisimple, with $\dim\D\le9$.
\end{proposition}
\begin{proof}
Let $\Gamma$ be the integral monodromy image on $V$ and $D$ the identity component of its Zariski closure over $\Q$. Take the Mumford--Tate group $G$ at a Hodge-generic point. The polarized integral variation of pure weight one comes from a smooth projective family on the smooth connected quasi-projective curve $U_\C$. This geometric variation is admissible and satisfies the good-variation hypothesis of Andr\'e. By the normality theorem of Deligne and Andr\'e in the Hodge-generic formulation of \cite[Theorem 3.4]{Gao}, $D$ is normal in $G^{\mathrm{der}}$. See also \cite[Proposition 7.5 and the paragraph following it]{DeligneMon} for the pure case and \cite[\S5, Theorem 1]{Andre}. Hence $\D$ is a semisimple ideal. We transport this statement to the computational base point, without assuming that $2$ is Hodge-generic.

If $D$ were trivial, a finite cover would trivialize monodromy. On that cover the period map would lift to a bounded realization of Siegel space. Each coordinate extends over the punctures by removability and is constant on the compactification. This contradicts the nonzero Higgs determinant in Section~\ref{local}.

Complex comparison at $2$ identifies $\D_\C$ with a subalgebra of the infinitesimal symplectic transformations on $H^1_{\mathrm{dR}}(X_2)\otimes_\Q\C$. Since $C$ is single-valued and horizontal, $\D_\C$ lies in $\ker\Psi_\C$. The kernel has dimension at most $64-54=10$ and also contains the scalar line, disjoint from the symplectic Lie algebra. Thus $\dim\D\le9$.
\end{proof}
\section{Recovering the Mumford group}\label{group}
The local matrices act by conjugation on $\D$ since $\Gamma$ normalizes $D$. This action, unlike the comparison coordinates of Section~\ref{witness}, is rational in a Betti basis.

\begin{lemma}\label{fixed}
The space $V^D$ cannot have dimension two.
\end{lemma}
\begin{proof}
The fixed space is rational and preserved by all of $\Gamma$. On a rational two-dimensional space an operator of order dividing seven is the identity, since the seventh cyclotomic polynomial $\Phi_7$ has degree six. On this space $M_0$ and $M_\infty$ would therefore be inverses, of orders dividing four and three, respectively. Both would be trivial, contradicting $M_0^2=-I$.
\end{proof}

\begin{proposition}\label{factors}
Over $\Ql$, $\D$ is a sum of three copies of $\slt$. The action of $\Gal(\Ql/\Q)$ on its three simple ideals is the action on the embeddings of $K$. The representation on $V_\C$ is the tensor product of the three standards.
\end{proposition}
\begin{proof}
The automorphism $\ad(M_1)$ of $\D$ has order seven. Otherwise it is trivial, forcing $\ad(M_0)$ and $\ad(M_\infty)$ to be trivial by the coprime orders argument. Since the loops generate monodromy, the closure would centralize $\D$, forcing $[\D,\D]=0$ in contradiction to Proposition~\ref{bound}. Hence the characteristic polynomial of $\ad(M_1)$ contains $\Phi_7$. In particular at least six dimensions move.

By the classification of simple complex Lie algebras, the nonzero semisimple possibilities up to dimension nine are $\slt^r$ for $1\le r\le3$, and $\sll$. For $\sll$ the irreducibles of dimension at most eight are the trivial module, the standard and its dual, their symmetric squares, and the adjoint. This follows from the dimension formula $(a+1)(b+1)(a+b+2)/2$. The six-dimensional modules would require their duals in a symplectic representation. The adjoint has only a symmetric invariant form up to scalar. The remaining faithful possibility is a standard, its dual and two trivial lines, excluded by Lemma~\ref{fixed}.

An automorphism of order seven cannot permute up to three ideals nontrivially. On each $\slt$ it is inner and either trivial or has eigenvalues $1,\zeta_7^a,\zeta_7^{-a}$ for $a\not\equiv0\bmod7$. At least six moving dimensions force $r=3$ and characteristic polynomial $(x-1)^3\Phi_7(x)$. The three ideals are distinguished by the traces
\[
 1+\zeta_7^a+\zeta_7^{-a},\qquad a=1,2,3,
\]
the roots of $x^3-2x^2-x+1$. Indeed $v=\zeta_7+\zeta_7^{-1}$ satisfies $p(v)=v^3+v^2-2v-1=0$ by pairing conjugate terms in $\Phi_7$. Hence
\[
 p(x-1)=(x-1)^3+(x-1)^2-2(x-1)-1=x^3-2x^2-x+1.
\]
Since $\ad(M_1)$ is rational this labelling is Galois-equivariant. Each trace generates $K$.

Use highest weights throughout, with $V(a,b,c)$ the external tensor product of the symmetric powers of degrees $a,b,c$, of dimension $(a+1)(b+1)(c+1)$. Every nonconstant triple occurs with both cyclic rotations and equal multiplicities by rationality. Two positive entries cost at least twelve dimensions per such orbit. A lone entry at least two costs at least nine. The only nontrivial constant triple fitting in dimension eight is $(1,1,1)$. Thus the only alternative to $V(1,1,1)$ in a nontrivial representation is
\begin{equation}\label{alt}
 V_\C\simeq V(1,0,0)\oplus V(0,1,0)\oplus V(0,0,1)\oplus\C^2 ,
\end{equation}
where the last summand is trivial. Lemma~\ref{fixed} excludes it.
\end{proof}

\subsection{Rational descent and real places}
By absolute irreducibility $\End_D(V)=\Q$. The semisimple Lie algebra of $G^{\mathrm{der}}$ is the sum of the ideal $\D$ and a commuting semisimple ideal. The latter acts by scalars, so is zero. Connectedness gives $D=G^{\mathrm{der}}$, and the connected centre of $G$ acts by scalars.

In $\End(V_{\Ql})$ the unital associative algebra generated by each simple ideal is a copy of $M_2(\Ql)$ on its tensor factor. These three matrix algebras commute. Their multiplication map from their tensor product is an isomorphism onto $\End(V_{\Ql})$, as one sees on matrix units. The stabilizer of any chosen ideal is $\Gal(\Ql/K)$, so its matrix algebra descends to a central simple algebra $\B$ of degree two over $K$. The other two are its conjugates. Multiplication is equivariant for the semilinear action permuting the factors, hence descends to
\[
 \Cor_{K/\Q}\B\xrightarrow{\ \sim\ }\End_\Q(V).
\]
Multiplying norm-one elements gives a homomorphism from $\Res_{K/\Q}\SL_1(\B)$ with finite central kernel. Its connected image has Lie algebra $\D$, so is $D$.

At a Hodge-generic point the Hodge circle lies in $D(\R)$ since it preserves the polarization and $G$ is the product of its connected scalar centre and $D$ up to finite kernel. Indeed the multiplier is a square on the scalar torus, so the identity component of its kernel is $D$. Lift the circle generator to the Lie algebra of the simply connected cover. On the three complex standards its eigenvalues are $\pm i c_j$ with $c_j$ real, by compactness of the lifted one-parameter group. The weight-one condition gives
\[
 (\epsilon_1 c_1+\epsilon_2 c_2+\epsilon_3 c_3)^2=1
 \qquad(\epsilon_j\in\{1,-1\}).
\]
Averaging over signs gives $\sum c_j^2=1$. Averaging after multiplication by $\epsilon_j\epsilon_k$ gives $c_jc_k=0$ for $j\ne k$. Thus exactly one real place is active. The other two factors commute with the Weil operator and preserve the polarization, so their images preserve the positive Hodge metric and are compact, since the factor maps have finite kernel and closed image. If all three were compact, the integral group $\Gamma\cap D(\R)$ would be finite. It has finite index in $\Gamma$, contradicting Proposition~\ref{bound}. Thus the active place is split and the other two are ramified. This is the Mumford representation.

\subsection{Horizontal and Betti endomorphisms}
The swap on $V_\C^{\otimes2}$ is the product of the three factor swaps. An odd number of alternating factors gives
\begin{equation}\label{sectors}
 \bigwedge^2 V_\C\simeq V(0,0,0)\oplus V(0,2,2)\oplus V(2,0,2)\oplus V(2,2,0).
\end{equation}
These irreducibles are pairwise inequivalent and self-dual. The trivial line is the polarization line. Any invariant nondegenerate symmetric pairing, in particular the cup pairing with $\theta^2$, makes the summands mutually orthogonal.

Evaluation injects the horizontal algebra over $\C(t)$ into the complex commutant of $\Gamma$, contained in the four-dimensional commutant of $D$ on $\bigwedge^2V_\C$. Indeed horizontal sections have no poles at ordinary points by the leading-term equation and are determined by one value. Lemma~\ref{certificate} supplies four distinct eigenvalues. The characteristic polynomial of $C$ is constant by transport, so Lagrange interpolation
\[
 P_\lambda=\prod_{\mu\ne\lambda}\frac{64C-\mu I}{\lambda-\mu}
\]
over the four eigenvalues in the table supplies four independent horizontal projectors over $\Q(t)$. All three complex algebras therefore agree. The projectors cut out the summands in \eqref{sectors} and are self-adjoint. Denote them by $P_L,P_1,P_2,P_3$, with the rank-nine projectors ordered as needed. This proves the split assertion also over $\Q$, since extension of constants preserves linear independence.

For the rational Betti structure, the zero entry of each nontrivial weight labels the omitted ideal. Proposition~\ref{factors} thus identifies the primitive scalar coordinates over $\Ql$ with the embeddings of $K$. Their invariant tuples are precisely $(\tau(x))_\tau$ for $x\in K$. Descent gives $K$ as the rational primitive commutant. This permutation of geometric factors by descent is distinct from the arithmetic action on absolute Hodge classes calculated below.

The generic Mumford--Tate group acts through $D$ and scalars, so the primitive Hodge commutant at a Hodge-generic point is precisely $K$. Each element is a single-valued flat operator since the full monodromy commutant equals the connected one. Preservation of the Hodge filtration is a closed holomorphic condition on the base and holds on the dense Hodge-generic locus. Rationality then gives Hodge type $(0,0)$ everywhere. This finishes the proof of Theorem~\ref{main}.
\section{Arithmetic descent}\label{arithmetic}

Fix $t_0\in U(\Q)$ and write $A=X_{t_0}$ and
$E=H^2_{\mathrm{prim}}(A,\Q)$. Write $E_{\mathrm{dR}}$ for its algebraic de Rham realization over $\Q$. The complexification of the flat Betti
algebra on primitive cohomology is the algebra of complex horizontal
endomorphisms of $W_0$. Its three primitive idempotents correspond under
Betti--de Rham comparison to $P_1,P_2,P_3$. The ordering of these
idempotents therefore determines the three distinct embeddings
$\tau_i\colon K\hookrightarrow\Ql$. Horizontal transport and
specialization give
\begin{equation}\label{eq:comp}
 x_{\mathrm{dR}}=\sum_{i=1}^3\tau_i(x)P_i(t_0)
 \qquad(x\in K).
\end{equation}
Here and below we identify $K$ with its family copy $K_{t_0}$.
The displayed identity uses the complex comparison isomorphism.
It holds also when $\End_{\h}(E)$ strictly contains $K_{t_0}$.

\begin{proof}[Proof of Theorem~\ref{gal}]
The perfect pairing $(v,w)\mapsto\int_A vw\theta^2$ on $E$ identifies $E^\vee$ with $E(2)$ as Hodge structures. Each $x\in\End_{\h}(E)$ consequently gives a Hodge class
\[
 x\in E\otimes E(2)\subset H^4(A^2,\Q)(2).
\]
Take its full comparison tuple, including the de Rham and finite adelic realizations. Deligne's theorem for the abelian variety $A^2$ makes this class absolute \cite[Theorem~2.11]{DeligneAH}. Algebraically closed base change \cite[Proposition~2.9]{DeligneAH} permits us to regard it over $\Ql$. The absolute Hodge action is semilinear on de Rham coefficients relative to the rational model. All the splittings used here are compatible with this action, by the polarization and the K\"unneth decomposition.

The connection is regular at $t_0$, so each rational horizontal
projector specializes to a rational endomorphism there. For
$\sigma\in\Gal(\Ql/\Q)$, equation~\eqref{eq:comp} gives
\begin{align*}
 (\sigma x)_{\mathrm{dR}}
 &=\sum_i\sigma(\tau_i(x))P_i(t_0)\\
 &=\sum_i\tau_i\bigl(\sigma|_K(x)\bigr)P_i(t_0)
 =\bigl(\sigma|_K(x)\bigr)_{\mathrm{dR}}.
\end{align*}
The second equality holds because $K/\Q$ is cyclic and hence its
automorphisms commute. The de Rham realization is injective on absolute
Hodge tensors. It follows that $K_{t_0}$ is stable under the arithmetic
action and that this action is restriction to $K$.

The trace pairing on $K_{t_0}\subseteq\End_{\h}(E)$ is
$(a,b)\mapsto 9\Tr_{K/\Q}(ab)$, since each embedding occurs with
multiplicity nine. In split coordinates the Gram matrix is $9I_3$, since $\Tr_E(P_iP_j)=9\delta_{ij}$. For comparison, in the rational basis $1,v,v^2$ the same pairing has matrix
\[
 9\begin{pmatrix}3&-1&5\\-1&5&-4\\5&-4&13\end{pmatrix},
\]
by taking power sums of the roots of $p$. Its nondegeneracy makes the trace-orthogonal
projection $\pr_K$ well defined. The trace of an endomorphism is compatible with the semilinear
action, and stability of $K_{t_0}$ makes $\pr_K$ equivariant.
For a codimension-two cycle $Z$ defined over a number field $k$, the
operator $z_Z$ in~\eqref{z} is fixed by $\Gal(\Ql/k)$. Indeed, each
operation defining it, including the use of the polarization and the
primitive projector, is compatible with the absolute Hodge action.
Consequently $\pr_K(z_Z)$ is fixed by that group.

If $K\nsubseteq k$, the cyclic cubic extension satisfies
$K\cap k=\Q$, and restriction maps $\Gal(\Ql/k)$ surjectively onto
$\Gal(K/\Q)$. We obtain
\[
 \pr_K(z_Z)\in\Q.
\]
At a Hodge-generic fibre the full primitive Hodge commutant is $K_{t_0}$,
so this assertion says that $z_Z$ is scalar. At special fibres the
assertion controls its trace-orthogonal component in the family algebra.
Other Hodge components may still be present.
\end{proof}

\begin{remark}
The Galois action at a Hodge-generic rational fibre also follows from
the Hodge filtration alone, once the Mumford representation and its
cyclic cubic commutant have been identified. In the highest-weight
notation for $\mathrm{SL}_2^3$, the representation on first cohomology
is $V(1,1,1)$. The three rank-nine eigenspaces in primitive second
cohomology have highest weights $(0,2,2)$, $(2,0,2)$ and $(2,2,0)$.
The Hodge circle acts through a single factor. The eigenspace with highest weight zero in
that factor is thus of pure type $(1,1)$, whereas the other
two each have Hodge numbers $(3,3,3)$ in types $(2,0),(1,1),(0,2)$.

Let $e_\tau$ denote the primitive idempotent of the de Rham
scalar extension of $K$ to $\Ql$ at the embedding $\tau$. Exactly one of these
idempotents has image contained in $F^1(E_{\mathrm{dR}}\otimes_{\Q}\Ql)$.
At a Hodge-generic fibre the entire primitive Hodge commutant is $K$,
so the absolute Hodge action determines an automorphism $\alpha_\sigma$
of $K$ for each $\sigma\in\Gal(\Ql/\Q)$. The eigenvalue identity
$x_{\mathrm{dR}}e_\tau=\tau(x)e_\tau$ implies
\[
 \sigma(e_\tau)=e_{\sigma\circ\tau\circ\alpha_\sigma^{-1}}.
\]
The Hodge filtration is defined over $\Q$. Thus the distinguished
idempotent $e_{\tau_0}$ is fixed, which yields
$\alpha_\sigma=\tau_0^{-1}\circ\sigma\circ\tau_0=\sigma|_K$,
using the abelian Galois group of $K$. The comparison-tuple argument
above also computes the action on the transported field at special
fibres by means of the explicit rational horizontal projectors.
\end{remark}
\section{The exceptional quotient and the local sectors}\label{quotient}
\subsection{Divisor products}
For a Hodge-generic fibre $A$ the map \eqref{z} on rational Hodge classes in $H^4(A^2,\Q)(2)$ induces an isomorphism modulo divisor products onto $K/\Q$. We give details to specify the normalization.

Write $m_k(a,b,c)$ for the multiplicity of $V(a,b,c)$ in $\bigwedge^k V$. For $a,b,c\ge0$ this is the coefficient of $s^kx^ay^bz^c$ in the Laurent polynomial
\[
 (1-x^{-2})(1-y^{-2})(1-z^{-2})
 \prod_{i,j,l\in\{-1,1\}}(1+sx^iy^jz^l).
\]
The product enumerates exterior weights. For each $\mathrm{SL}_2$ character the identity
$(1-x^{-2})(x^a+x^{a-2}+\cdots+x^{-a})=x^a-x^{-a-2}$ isolates the dominant weight. Extracting coefficients gives $m_4(0,0,0)=m_3(1,1,1)=1$. All the irreducibles are self-dual, so the dimension in bidegree $(p,4-p)$ is
\[
 \sum_{a,b,c\ge0}m_p(a,b,c)\,m_{4-p}(a,b,c).
\]
Together with \eqref{sectors} this gives $1,1,4,1,1$ for $p=4,3,2,1,0$. Twisting cancels the central weights.

There are three divisor classes up to rational span, by the same count in degree two and the Lefschetz $(1,1)$ theorem. Use $\theta_1,\theta_2$ pulled back from the factors and $\xi=m^*\theta-\theta_1-\theta_2$ for addition $m$. The three are independent by bidegree. For the ordered products
\[
 \theta_1^2,\quad\theta_2^2,\quad\theta_1\theta_2,\quad
 \theta_1\xi,\quad\theta_2\xi,\quad\xi^2
\]
the matrix of intersection against $(\theta_1+\theta_2)^4$ divided by $576$ is
\[
 \begin{pmatrix}
 1&6&4&0&0&-2\\
 6&1&4&0&0&-2\\
 4&4&6&0&0&-3\\
 0&0&0&-2&-3&0\\
 0&0&0&-3&-2&0\\
 -2&-2&-3&0&0&6
 \end{pmatrix}
 \qquad\text{with determinant }1125.
\]
Indeed $\int_{A^2}(a\theta_1+b\theta_2+c\xi)^8=8!(ab-c^2)^4$ by expanding in four symplectic pairs, each contributing $ab-c^2$ to the divided power. Four differentiations followed by evaluation at $(1,1,0)$ and multiplication by $4!/8!$ give the entries before division by $576=4!^2$. For example the $(1,1)$ entry before division is $4!\,\partial_a^4(ab-c^2)^4|_{(1,1,0)}=576$. The two blocks on indices $\{1,2,3,6\}$ and $\{4,5\}$ of the displayed matrix (numbered from one) have determinants $-225$ and $-5$, respectively.

The divisors are invariant under the diagonal symplectic group, and primitive second cohomology is its irreducible second fundamental representation. Their products therefore act by scalars on $E$. The perfect primitive pairing identifies the primitive middle Hodge tensors with $\End_{\h}(E)$, so \eqref{z} is surjective on Hodge classes. The quotient has dimension $8-6=2$, giving the asserted isomorphism. This dimension argument does not produce cycles representing either exceptional direction.

\subsection{Logarithmic residues at \texorpdfstring{$t=1$}{t=1}}
Take the canonical logarithmic extension on the exterior square itself, with exponents in $[0,1)$ \cite[II, 5.4--5.6]{DeligneReg}. We do not assume that this extension commutes with exterior powers. Finite local monodromy gives a semisimple residue. A commuting endomorphism preserves each local eigenspace and extends in the corresponding logarithmic frame. Thus the projectors have regular limits.

On each simple ideal $\ad(M_1)$ has exponents $\{0,a,-a\}$ modulo seven in units of $1/7$, with $a=1,2,3$ up to order. The action on a rank-nine summand is the tensor product of two such adjoint actions. Indeed $M_1$ induces inner automorphisms on each ideal. After lifting them to the three standards, it differs from the tensor product by a scalar by Schur's lemma. Symplecticity forces that scalar to be $\pm1$, which disappears on the exterior square. Adding the exponent sets modulo seven gives the following multiplicities. The pair in the first column specifies the two factors retained.
\begin{center}
\begin{tabular}{c|rrrrrrr}
\toprule
Factors & $0$&$1/7$&$2/7$&$3/7$&$4/7$&$5/7$&$6/7$\\\midrule
$1,2$&1&2&1&1&1&1&2\\
$1,3$&1&1&1&2&2&1&1\\
$2,3$&1&1&2&1&1&2&1\\
$L$&1&0&0&0&0&0&0\\\bottomrule
\end{tabular}
\end{center}
Each exponent occurs four times. These data give neither a marking on a limiting CM abelian variety nor a specialization or lifting of an algebraic cycle.

\appendix
\section{Exhaustiveness and independent checks}\label{app}
\subsection{Pole bounds}
Here is a second route to the horizontal algebra dimension, independent of the group argument. Use the initial logarithmic gauges of Section~\ref{local}, before the extra resonance shifts. In a logarithmic frame a horizontal endomorphism with leading term $u^{-m}A$, $m>0$, satisfies $[\delta(R),A]=mA$. The largest positive integral difference of pairwise exponent sums bounds $m$. Returning to the original frame adds at most the spread of the Smith exponents on the exterior square, by conjugation. For the diagonal gauges these exponents are the pairwise sums of the displayed powers. At $1$ the constant matrix $(Ne_0,Ne_1,e_0,\ldots,e_5)$ is invertible, giving powers $-1,-1,0,0,0,0,0,0$ on first cohomology.
\begin{center}
\begin{tabular}{crrr}\toprule
Point & Integral gap & Spread & Pole bound\\\midrule
$0$&1&5&6\\$1$&1&2&3\\$\infty$&1&3&4\\\bottomrule
\end{tabular}
\end{center}
Thus $fC$ is polynomial of degree at most $6+3+4=13$ for every rational horizontal operator. The rank $780$ in Lemma~\ref{certificate} gives an upper bound of four on the dimension of the solution space, also over $\C$ since the system is rational. The four spectral projectors give equality independently of Section~\ref{group}.

\subsection{The rank-twelve check}
This yields a second exclusion of \eqref{alt}. In that case the trivial space $T$ of dimension two and the sum $N$ of all nontrivial isotypic components of dimension six are canonical. The full monodromy normalizes $D$ and preserves both spaces, including when its closure is disconnected. Projection to $T\otimes N$ along $\bigwedge^2T\oplus\bigwedge^2N$ gives an invariant idempotent of rank twelve. The explicit logarithmic gauges imply regular singularity. Full faithfulness of regular-singular comparison \cite[I, 2.17 and II, 5.9]{DeligneReg} makes the projection horizontal over $\C(t)$. Yet the split algebra computed above permits only ranks
\[
 0,1,9,10,18,19,27,28,
\]
the subset sums of $1,9,9,9$. This proves the contradiction without using a commutant dimension deduced from the desired tensor representation.

\subsection{Reproduction}
The rational algorithm in Lemma~\ref{certificate} specifies the witness using only the curve. The modular implementation uses all ten primes
\begin{align*}
 &1009,\ 1013,\ 10000019,\ 10000079,\ 10000103,\\
 &10000121,\ 10000139,\ 10000141,\ 10000169,\ 10000189.
\end{align*}
Each gives rank $780$ with the stated free coordinates. For the product $m$ of these primes use numerator and positive denominator bounded by $\lfloor\sqrt{m/2}\rfloor$ and then check \eqref{eq:clear} over $\Q$. No probabilistic inference is required. The preceding instructions specify the computation independently of any software archive. The companion archive on Zenodo (DOI \mbox{\href{https://doi.org/10.5281/zenodo.25505209}{10.5281/zenodo.25505209}}) contains the programs, input data, logs and a checksum manifest in \mbox{\texttt{Hexagon-Paper-II-Evidence-v4.zip}}. From the extracted directory run
\begin{verbatim}
python3 checks/verify.py
python3 checks/regenerate/regenerate.py --jobs 1
python3 checks/algebra.py
python3 checks/independent.py
\end{verbatim}
These commands require Python and SymPy. Regeneration also requires a C++17 compiler. The first checks the curve, connection, gauges, rational witness and minor. The second solves the ten systems anew. The third checks the weights, subset sums, traces and intersection matrix. The fourth tests the invariant counts by a different method. On the five weight-zero spaces of dimensions $8,32,52,32,8$, the stacked raising operators have ranks $7,31,48,31,7$. Their joint kernels are the invariant spaces.

For comparison, the independent braid calculation in the archive gives commutation ranks $63$ on first cohomology and $780$ on its exterior square modulo $1009$. Exact elimination gives a primitive Betti commutant of dimension three with generator $T$ satisfying $T^3+T^2-65T+167=0$. The cubic is irreducible by the rational root test and has root $7+2v-4v^2$ for $v=\zeta_7+\zeta_7^{-1}$. This calculation is supplementary. Neither the Betti matrices nor a period matching between the two bases enters the proof.

\section*{Disclosure}
Created with the help of my AI assistant. AI systems contributed substantially to the arguments, code, computations and exposition. ChatGPT, Claude, Muse, Dot, Gemini and Perplexity were used in drafting or checking the work. These checks do not constitute independent human peer review. The author takes responsibility for the manuscript. The companion materials describe the checks, disagreements and limitations so that readers can reproduce and challenge the results.

\end{document}